\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage{indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Rational limits of log canonical thresholds under principalization},pdfauthor={Qiyue Tang},pdfsubject={Log canonical thresholds in positive characteristic},pdfkeywords={log canonical threshold, rational limit, principalization, generic limit}}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}

\DeclareMathOperator{\lct}{lct}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Cont}{Cont}

\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\OO}{\mathcal O}
\renewcommand{\aa}{\mathfrak a}
\newcommand{\bb}{\mathfrak b}
\newcommand{\mm}{\mathfrak m}
\newcommand{\UU}{\mathcal U}
\newcommand{\LP}{\mathrm{LP}}
\title{Rational limits of log canonical thresholds\\under principalization}
\author{Qiyue Tang}
\date{December 7, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that every convergent sequence of ordinary log canonical thresholds in fixed smooth ambient dimension and fixed positive characteristic has a rational limit, assuming log principalization on smooth varieties and on the corresponding complete regular local rings, addressing the classical accumulation problem (Koll\'ar, 1995). The principalization input is stated in Theorem~B(iii) of the Resolution Lean project overview. The argument uses Zhu's jet-space formula and the generic-limit method of de Fernex and Musta\c t\u a. We also prove rationality when the characteristics tend to infinity, using characteristic-zero principalization.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 14B05; Secondary 14E15, 14E18, 14G17.
\par\textbf{Keywords.} Log canonical threshold, rational limit,
positive characteristic, principalization, generic limit.}
\endgroup

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $X$ be a smooth variety over an algebraically closed field, let $x$
be a closed point with maximal ideal $\mm_x\subseteq\OO_{X,x}$,
and let $\aa$ be a nonzero ideal near $x$ with
$\aa_x\subseteq\mm_x$. Its log canonical threshold is
\begin{equation}\label{eq:definition}
 \lct_x(X,\aa)=
 \inf_{\substack{E\\x\in c_X(E),\ \ord_E(\aa)>0}}
 \frac{A_X(E)}{\ord_E(\aa)}.
\end{equation}
Here $E$ is a prime divisor on a normal proper birational model
$\pi:Y\to X$,
$c_X(E)$ is its closed centre, and
$A_X(E)=1+\ord_E(K_{Y/X})$ is its log discrepancy.
The order $\ord_E$ is normalized to have value group $\Z$;
$\ord_E(\aa)$ is the minimum of the orders of local generators.
The relative canonical divisor is $K_{Y/X}=K_Y-\pi^*K_X$, with
compatible canonical divisors on the two models.
The centre in \eqref{eq:definition} may have positive dimension.
The invariant measures the largest exponent $t$ for which
$A_X(E)-t\ord_E(\aa)\geq0$ for every divisor relevant at $x$.

The possible threshold values in fixed dimension have a structure
that is stronger than rationality of each individual value.
Koll\'ar's Santa Cruz lectures, published in 1997
\cite[\S8.21.2]{Kollar1997}, posed the classical accumulation problem:
thresholds in one lower dimension should describe accumulation in the
next dimension. McKernan and Prokhorov established a three-dimensional
accumulation theorem in characteristic zero
\cite[Theorem~1.1]{MP2004}.

For ideals on smooth varieties in characteristic zero,
de Fernex and Musta\c t\u a proved that the threshold set, with zero
included, is closed. In particular, every convergent sequence in fixed
dimension has a rational limit. They also described the accumulation
points approached from above in terms of one lower dimension
\cite[Theorems~1.3 and~1.5, Corollary~1.4]{dFM2009}.
Their proof realizes a numerical limit as the threshold of an ideal
in a power series ring over an extension field. This generic-limit
construction is the starting point of the present argument.

The ascending chain condition imposes a different restriction on
thresholds. De Fernex, Ein and Musta\c t\u a proved it for smooth
varieties in characteristic zero, using an effective form of ideal-adic stability
\cite{dFEM2010}. Hacon, McKernan and Xu established ACC for log canonical
pairs in characteristic zero with prescribed coefficient sets
satisfying the descending chain condition,
and obtained an
accumulation theorem with additional hypotheses on the coefficient
set \cite[Theorems~1.1 and~1.11]{HMX2014}.

In characteristic zero, Musta\c t\u a expressed thresholds in
terms of dimensions of jet schemes \cite{Mustata2002}.
Ein, Lazarsfeld and Musta\c t\u a related irreducible cylinders
in arc spaces to divisorial valuations \cite{ELM2004}.
In positive characteristic, the divisorial definition
\eqref{eq:definition} remains available.
Zhu extended the correspondence between divisorial valuations and
cylinders in arc spaces to smooth varieties over perfect fields
\cite[Theorems~A and~B]{Zhu2017}. The resulting local jet formula
provides uniform control of thresholds under truncation.
For surfaces, Ishii obtained threshold and discrepancy results using
monomial methods \cite{Ishii2021}; the current surface lifting theorem
gives a further comparison with characteristic zero
\cite{Ishii2026}. Earlier conditional results for individual threshold
values appear in \cite[Proposition~4.5]{Ishii2019}.
The higher-dimensional lifting obstruction exhibited by Koll\'ar
\cite[Remarks~7--8]{Kollar2026} makes the hypotheses of such comparisons
substantive.

We consider the positive-characteristic rational-limit problem in the
following precise form. For $n\geq1$ and a prime $p$, let
\[
 \mathcal T_{n,p}
 =
 \{0\}\cup
 \left\{\lct_x(X,\aa):
 \begin{array}{l}
 X\text{ is smooth of dimension }n\text{ over an algebraically}\\
 \text{closed field of characteristic }p,\quad
 x\text{ is a closed point},\\
 0\ne\aa_x\subseteq\mm_x
 \end{array}\right\}.
\]
The ground field may vary. We ask whether every real limit of a
sequence in $\mathcal T_{n,p}$ is rational.
The exponent of the ideal in this definition is one.

\begin{definition}\label{def:principalization}
Let $X$ be a regular integral Noetherian scheme and let $\aa\ne0$ be
a coherent ideal. A \emph{log principalization} of $\aa$ is a proper
birational morphism $\pi:Y\to X$ such that $Y$ is regular,
$\aa\OO_Y=\OO_Y(-F)$ for an effective Cartier divisor $F$,
and the union of $\Supp F$ and all exceptional prime divisors is
a strict normal-crossings divisor. We require $\pi$ to be an
isomorphism over $X\setminus V(\aa)$. Strict normal crossings means
that, at every point, the distinct boundary components are defined
by distinct members of a regular system of parameters.
\end{definition}

\begin{hypothesis}[$\LP_{n,p}$]\label{hyp:LP}
For every algebraically closed field $K$ of characteristic $p$,
nonzero coherent ideals admit log principalizations on each of the
following schemes:
\begin{enumerate}[label=(\roman*)]
\item smooth $n$-dimensional varieties over $K$;
\item $\Spec K[[x_1,\ldots,x_n]]$.
\end{enumerate}
\end{hypothesis}

The second clause concerns ordinary schemes over a complete local
ring. Its quantifier includes the extension fields occurring in a
generic-limit construction. The quasi-excellent principalization
statement recorded in \cite[\S2, Theorem~B(iii)]{Resolution2026}
would supply this hypothesis; Proposition~\ref{prop:ffinite}
checks the complete local rings in that formulation.

\begin{theorem}\label{thm:fixed}
Fix $n\geq1$ and a prime $p$. Assume $\LP_{n,p}$.
Every convergent sequence in $\mathcal T_{n,p}$ has a rational limit.
More precisely, if $c_i\in\mathcal T_{n,p}$ and $c_i\to c>0$,
there are an algebraically closed field $K$ of characteristic $p$
and a nonzero ideal
$\aa\subseteq(x_1,\ldots,x_n)K[[x_1,\ldots,x_n]]$ such that
\[
 c=\lct_{K[[x_1,\ldots,x_n]]}(\aa).
\]
\end{theorem}

There is a separate assertion for characteristics tending to infinity.

\begin{theorem}\label{thm:varying}
Fix $n\geq1$. Let $p_i$ be primes tending to infinity, and let
$c_i\in\mathcal T_{n,p_i}$. If $c_i\to c$, then $c$ is rational.
For $c>0$, the limit is the threshold of a nonzero ideal in
$K[[x_1,\ldots,x_n]]$ for an algebraically closed field $K$ of
characteristic zero.
\end{theorem}

Theorem~\ref{thm:varying} uses characteristic-zero principalization,
which is established. It is a consequence of the finite-order
spreading and nonstandard methods also developed in
\cite{BHMM2012}. The theorem of that paper concerns limits of
$F$-pure thresholds; here the values in positive characteristic are the
divisorial thresholds in \eqref{eq:definition}.

\begin{corollary}\label{cor:allp}
Fix $n\geq1$ and assume $\LP_{n,p}$ for every prime $p$.
Every convergent sequence in $\bigcup_p\mathcal T_{n,p}$ has a
rational limit.
\end{corollary}

The proof of Theorem~\ref{thm:fixed} has three steps. First, thresholds
of ideals with the same image modulo $\mm_x^d$ differ by at most $n/d$.
Second, at each fixed order $d$, geometric thresholds are constant
on finitely many constructible parameter strata. Third, an ultraproduct
of compatible truncated ideals yields one ideal in a complete regular
local ring. Its threshold equals the given limit and is a finite
minimum of rational discrepancy ratios. We give the truncation,
spreading, and complete-local arguments explicitly.

\section{Local thresholds and truncation}\label{sec:jets}

Throughout this section the ground field $k$ is algebraically closed
of arbitrary characteristic. Ideals are coherent near the specified
points. We set $\lct_x(0)=0$ and $\lct_x(\OO_X)=+\infty$.
For nonzero proper ideals, inclusion and positive integral powers give
\begin{equation}\label{eq:elementary}
 \aa\subseteq\bb\ \Longrightarrow\
 \lct_x(\aa)\leq\lct_x(\bb),
 \qquad
 \lct_x(\aa^r)=\frac{\lct_x(\aa)}r.
\end{equation}
Indeed, $\ord_E(\aa)\geq\ord_E(\bb)$ and
$\ord_E(\aa^r)=r\ord_E(\aa)$ for every divisor $E$.

\subsection{The local arc-space input}

For a smooth variety $X$ of dimension $n$ and an integer $m\geq0$,
write $X_m$ for its scheme of $m$-jets and $X_\infty$ for its space
of arcs. Their points over
a field extension $L$ are morphisms from
$\Spec L[t]/(t^{m+1})$ and $\Spec L[[t]]$, respectively. Let
$\psi_m:X_\infty\to X_m$ be truncation and
$\pi_m:X_m\to X$ the base-point map. A cylinder is the inverse image
of a constructible subset of some $X_m$. Its codimension is computed
at any sufficiently large finite level, using
$\dim X_m=(m+1)n$. For an arc $\gamma$, let $\ord_\gamma(\aa)$
be the least $t$-order of the pullbacks of local generators of $\aa$,
with order $+\infty$ for the zero ideal. For an irreducible cylinder
$C$, let $\ord_C(\aa)$ be this order at its generic arc. For $r\geq1$, put
\[
 \Cont^{\geq r}(\aa)
 =\{\gamma:\ord_\gamma(\aa)\geq r\}.
\]
This is the inverse image of the $(r-1)$-jet scheme of $V(\aa)$.

We use Zhu's local arc-space formula
\cite[Theorem~A, Lemma~3.7, Proposition~3.8]{Zhu2017}.
Its incidence condition uses the closure of the base image.
The contact components and the chosen divisorial cylinders have
closed base images, as follows. Scaling $t\mapsto st$ for $s\ne0$
preserves each contact component: the multiplicative group is
connected and permutes a finite set of components at a finite jet
level. The divisorial cylinder in Zhu's construction is the closure
of the image of a divisor contact locus of fixed positive order, so it is
also invariant under scaling. For any such closed cylinder $C$,
specializing the scaling parameter to $s=0$ puts the constant arc
at each base point in $C$. If $\sigma:X\to X_\infty$ is the
constant-arc section, then $\psi_0(C)=\sigma^{-1}(C)$, which is
closed. Thus actual base images can be used for these cylinders.

The threshold $\lct_x(\aa)$ is the infimum of
$\codim C/\ord_C(\aa)$ over non-dominating irreducible closed
cylinders of positive $\aa$-order whose base images meet $x$.
Equivalently, if
$h_r(\aa;x)$ is the least codimension of a component of
$\Cont^{\geq r}(\aa)$ whose base image meets $x$, then
\begin{equation}\label{eq:jetformula}
 \lct_x(\aa)=\inf_{r\geq1}\frac{h_r(\aa;x)}r.
\end{equation}
For each prime divisor $E$ and positive integer $q$, the same theorem
provides a closed irreducible cylinder with valuation
$q\ord_E$ and codimension $qA_X(E)$, whose base image meets every
point of $c_X(E)$.

\begin{lemma}\label{lem:etale}
Local thresholds are unchanged by an \'etale morphism at the
specified point, and by extension between algebraically closed
ground fields.
\end{lemma}
\begin{proof}
For an \'etale morphism $u:U\to X$, formal \'etaleness gives
$U_m=U\times_X X_m$. The contact loci are the corresponding
inverse images. At points above the chosen base point, \'etale
maps preserve local dimensions and codimensions. Each contact
component relevant downstairs has a lift locally at the chosen
point, and each upstairs component has the same local codimension
as its image. Formula~\eqref{eq:jetformula} gives the assertion.

For a field extension, jet schemes and contact loci commute with
base change. Dimensions are preserved. Passing between algebraically
closed fields preserves the nonemptiness of the incidence with the
specified point and the dimensions of the relevant geometric
components. Apply \eqref{eq:jetformula} again.
\end{proof}

\begin{lemma}[Product formula]\label{lem:product}
Let $X,Y$ be smooth varieties, $x\in X$, $y\in Y$ closed points,
and $\aa,\bb$ nonzero proper ideals at those points.
For the two projections from $X\times Y$,
\[
 \lct_{(x,y)}
 \bigl(p_X^{-1}\aa\cdot\OO_{X\times Y}
       +p_Y^{-1}\bb\cdot\OO_{X\times Y}\bigr)
 =\lct_x(\aa)+\lct_y(\bb).
\]
\end{lemma}
\begin{proof}
Denote the sum ideal by $\mathfrak j$.
An arc has order at least $r$ on $\mathfrak j$ exactly when
its two projections have order at least $r$ on $\aa$ and $\bb$.
Thus
\[
 \Cont^{\geq r}(\mathfrak j)
 =\Cont^{\geq r}(\aa)\times\Cont^{\geq r}(\bb).
\]
Over an algebraically closed field, products of irreducible finite-level
components are irreducible. Codimensions add, and the base image
meets $(x,y)$ exactly when the two base images meet $x,y$.
Consequently
\[
 h_r(\mathfrak j;(x,y))
 =h_r(\aa;x)+h_r(\bb;y).
\]
Each term divided by $r$ is at least its threshold, so
\eqref{eq:jetformula} gives the lower bound.

For the upper bound choose divisors $E,F$ relevant at $x,y$ and write
$e=\ord_E(\aa)>0$, $f=\ord_F(\bb)>0$.
Choose a positive common multiple $r$ of $e$ and $f$.
The divisorial cylinders associated to $(r/e)\ord_E$ and
$(r/f)\ord_F$ have codimensions
$(r/e)A_X(E)$ and $(r/f)A_Y(F)$.
Their product is a closed irreducible cylinder with $\mathfrak j$-order
$r$ and base image meeting $(x,y)$. The cylinder formula yields
\[
 \lct_{(x,y)}(\mathfrak j)
 \leq\frac{A_X(E)}e+\frac{A_Y(F)}f.
\]
Choose $E$ and $F$ separately within any prescribed positive error
of the two infima in \eqref{eq:definition}, and let that error tend
to zero.
\end{proof}

\begin{proposition}[Uniform truncation]\label{prop:truncation}
Let $X$ be smooth of dimension $n$, let $x$ be a closed point, and
let $0\ne\aa_x\subseteq\mm_x$. For every $d\geq1$,
\begin{equation}\label{eq:truncation}
 0\leq
 \lct_x(\aa+\mm_x^d)-\lct_x(\aa)
 \leq\frac nd.
\end{equation}
If $\aa+\mm_x^d=\bb+\mm_x^d$, then
\[
 |\lct_x(\aa)-\lct_x(\bb)|\leq n/d.
\]
\end{proposition}
\begin{proof}
Zhu's smooth-divisor restriction inequality
\cite[Corollary~4.5]{Zhu2017} gives
$\lct_x(H,\mathfrak c\OO_H)\leq\lct_x(X,\mathfrak c)$ when
$H$ is smooth through $x$. Near $(x,x)$, the diagonal of
$X\times X$ is the successive intersection of $n$ smooth divisors:
choose \'etale coordinates $u_1,\ldots,u_n$ and use
$u_j\circ p_1-u_j\circ p_2=0$. At each stage their differentials are
independent near the diagonal. Applying restriction successively and
then Lemma~\ref{lem:product} gives
\begin{equation}\label{eq:sum}
 \lct_x(\aa+\bb)\leq\lct_x(\aa)+\lct_x(\bb).
\end{equation}

In \'etale coordinates, order at least $r$ on $\mm_x^d$ requires
order at least $\lceil r/d\rceil$ on each coordinate. The contact locus
has codimension $n\lceil r/d\rceil$. Therefore
\[
 \lct_x(\mm_x^d)
 =\inf_{r\geq1}\frac{n\lceil r/d\rceil}{r}=\frac nd.
\]
Use \eqref{eq:sum} with $\bb=\mm_x^d$ and use inclusion for
the lower bound. If the two truncations agree, both original
thresholds belong to the interval of length $n/d$ ending at the
common truncated threshold. This proves the last assertion.
\end{proof}

\begin{lemma}[Polynomial truncations]\label{lem:polytrunc}
Let $\aa$ be a coherent ideal on a smooth pointed germ $(X,x)$ of
dimension $n$. Choose \'etale coordinates sending $x$ to
$0\in\A_k^n$. For each $d\geq1$ there is
an ideal $J_d\subseteq k[x_1,\ldots,x_n]/(x_1,\ldots,x_n)^d$
whose polynomial inverse image $\bb_d$ satisfies
\[
 \lct_x(\aa+\mm_x^d)=\lct_0(\A_k^n,\bb_d).
\]
The images $J_d$ are compatible under truncation, with surjective
transition maps $J_{d+1}\to J_d$.
\end{lemma}
\begin{proof}
The local \'etale map has residue field $k$ at both points, so
formal \'etaleness identifies its quotients by the $d$th powers of the
maximal ideals. Let $J_d$ be the image of $\aa$ in this quotient.
The inverse image of $J_d$ on $X$ is $\aa+\mm_x^d$; its inverse image
on affine space is $\bb_d$. Their germs are \'etale pullbacks, so
Lemma~\ref{lem:etale} gives equality of thresholds. Both $J_d$ and
$J_{d+1}$ are images of the same ideal, which proves compatibility
and surjectivity.
\end{proof}

\section{Thresholds over complete local rings}\label{sec:formal}

Fix an algebraically closed field $K$, put
$R=K[[x_1,\ldots,x_n]]$, and write $\mm=(x_1,\ldots,x_n)$.
Relative canonical divisors on regular excellent schemes are defined
using their dualizing line bundles and the birational identification
at the generic point. This agrees with the usual canonical divisor
on smooth varieties. The rings used here have dualizing complexes.

For $\Spec R$ we use definition~\eqref{eq:definition} with its closed
point; write $\lct_R$ for its threshold and
$A_R(v)=A_{\Spec R}(v)$ for a log discrepancy. We first give the
regular-scheme discrepancy calculation used to evaluate it.

\begin{lemma}\label{lem:relativecanonical}
Let $f:Z\to Y$ be a finite-type birational morphism of regular
integral excellent schemes with compatible dualizing complexes.
The relative canonical divisor $K_{Z/Y}$ is effective. Its
construction commutes with flat base change whenever the schemes
after base change are regular, and it is transitive under composition.
\end{lemma}
\begin{proof}
Locally factor $f$ as a closed immersion $Z\hookrightarrow P$
followed by a smooth projection $P\to Y$ of relative dimension $q$.
The immersion is regular since its source and target are regular
\cite[Tag~0E9K]{Stacks}. Write its ideal as $I$. The conormal
presentation is
\[
 [I/I^2\xrightarrow{d}\Omega_{P/Y}|_Z].
\]
Its virtual rank is zero on the generic point, where $f$ is an
isomorphism, and hence everywhere on the integral scheme $Z$.
Both terms consequently have rank $q$. Koszul adjunction for the
regular immersion, followed by smooth duality, identifies the
relative dualizing line with
\[
 \omega_{Z/Y}
 =\det(\Omega_{P/Y}|_Z)\otimes\det(I/I^2)^{-1};
\]
the two shifts, $q$ and $-q$, cancel
\cite[Tags~0E4B, 0AU3]{Stacks}.
The determinant of $d$ is a regular section of this line. In a
regular-sequence presentation $I=(g_1,\ldots,g_q)$ with relative
coordinates $t_1,\ldots,t_q$, its coefficient is
$\det(\partial g_i/\partial t_j)$. It is nonzero because the
conormal complex is acyclic on the isomorphism locus. The
determinant trivialization of that acyclic complex identifies this
section with $1$ under the birational generic identification
\cite[Tag~0FJW]{Stacks}. Its divisor is therefore $K_{Z/Y}$,
which is effective.

The regular-sequence presentation and its conormal complex commute
with flat base change, as does the determinant section. Adjunction
under composition, or the determinant of the cotangent transitivity
triangle, gives
$K_{W/Y}=K_{W/Z}+g^*K_{Z/Y}$ for a further regular birational
morphism $g:W\to Z$. This proves both compatibilities.
\end{proof}

\begin{lemma}[Normal-crossings discrepancy]\label{lem:snc}
Let $Y$ be as in Lemma~\ref{lem:relativecanonical} and let
$B=\sum_j b_jD_j$ have strict normal-crossings support, with real
coefficients $b_j\leq1$. For every normalized divisorial valuation
$v$ with a centre on $Y$,
\[
 A_Y(v)-\sum_jb_jv(D_j)\geq0.
\]
In particular, for a reduced normal-crossings boundary,
\begin{equation}\label{eq:snc}
 A_Y(v)\geq\sum_jv(D_j).
\end{equation}
\end{lemma}
\begin{proof}
Represent $v=\ord_E$ on a normal birational model. The local ring
at the generic point $\eta_E$ is a discrete valuation ring.
Excellence makes the regular locus open, so there is a regular
neighborhood $Z$ of $\eta_E$ mapping to $Y$. By
Lemma~\ref{lem:relativecanonical}, the integer
$k_Y=v(K_{Z/Y})$ is nonnegative.

Let $W$ be the closure of the centre of $v$ on $Y$, and put
$c=\codim_YW$. At its generic point, the equations of the boundary
components containing $W$ form part of a regular system of
parameters of the $c$-dimensional regular local ring. Let their
number be $r\leq c$, and extend their equations to parameters
$x_1,\ldots,x_c$.
After shrinking around this generic point, these parameters
generate the ideal of $W$, the centre is regular, and its
intersections with the coordinate boundary are regular of the
required codimensions. Indeed, these assertions hold at that
point and their regular loci are open. Components not containing
$W$ can be removed from this neighborhood.

If $c\geq2$, let $f:Y'\to Y$ be the blowup of $W$.
The new model $Y'$ is regular and its
exceptional divisor $F$ has
\begin{equation}\label{eq:centerblowup}
 K_{Y'/Y}=(c-1)F.
\end{equation}
For completeness, on the chart with exceptional parameter $x_k$,
the equations are $x_i-x_kt_i=0$ for $1\leq i\leq c$, $i\ne k$.
The relative Jacobian determinant is, up to sign, $x_k^{c-1}$,
which proves \eqref{eq:centerblowup}. The exceptional equation
$x_k=0$ and the strict-transform equations $t_i=0$ also show that
the total coordinate boundary is again strict normal crossings.

Let $I_W$ denote the ideal of $W$. Its pullback is principal in
$\OO_{Z,\eta_E}$, so it is invertible near $\eta_E$. The universal
property of the blowup lifts the morphism to $Y'$ on that
neighborhood. Since $v(I_W)$ is a positive integer, transitivity
gives
\[
 k_{Y'}=k_Y-(c-1)v(I_W)<k_Y.
\]
The new integer is again nonnegative. Repeating the construction
at the successive generic centres must terminate after finitely
many steps with a centre of codimension one.

At each step define $B'$ by
$K_{Y'}+B'=f^*(K_Y+B)$. The old strict-transform coefficients
are unchanged, while the new exceptional coefficient is
\[
 b_F=\sum_{D_j\supseteq W}b_j-(c-1)\leq r-c+1\leq1.
\]
Thus all coefficients remain at most one; negative coefficients
are allowed. The support, including zero-coefficient components
if needed, remains normal crossings.

Write $B_{\mathrm{final}}$ for the boundary on the final model,
and let $G$ be the prime divisor which is the centre there.
Its discrete valuation ring is dominated by that of $v$ and has
the same fraction field. These valuation rings agree: if $t$ is
a uniformizer of the former, every nonzero fraction is $t^m u$
with $u$ a unit, so its $v$-value is $m v(t)$; normalization forces
$v(t)=1$. Consequently $v=\ord_G$. The discrepancy identity gives
\[
 A_Y(v)-v(B)=1-\operatorname{coeff}_G(B_{\mathrm{final}})\geq0,
\]
as required. This is also the normal-crossings criterion in
\cite[\S2.5, following Definition~2.28]{BMP2023}.
\end{proof}

\begin{lemma}[Evaluation on a principalization]\label{lem:evaluation}
Let $X$ be a regular scheme in this setting, let $\aa$ be a
nonzero coherent ideal on $X$, and let $x\in V(\aa)$ be a closed
point. Suppose that $\pi:Y\to X$ is a log principalization of $\aa$.
Write, on the common normal-crossings boundary,
\[
 \aa\OO_Y=\OO_Y\left(-\sum_j N_jD_j\right),
 \qquad
 K_{Y/X}=\sum_j (A_j-1)D_j.
\]
Zero coefficients are included when needed.
Then
\begin{equation}\label{eq:minimum}
 \lct_x(X,\aa)
 =\min_{\substack{N_j>0\\x\in\pi(D_j)}}\frac{A_j}{N_j}.
\end{equation}
For $X=\Spec R$, all nonempty images $\pi(D_j)$ contain the closed
point, and this minimum is a positive rational number.
\end{lemma}
\begin{proof}
Shrink near $x$ to remove the finitely many boundary components
whose images avoid $x$. Let $t$ be the displayed minimum.
For every divisor $v$ over $X$ with centre relevant at $x$, properness
gives its centre on $Y$. Transitivity of canonical divisors and the
monomial expression for the ideal give
\[
 A_X(v)=A_Y(v)+\sum_j(A_j-1)v(D_j),
 \qquad
 v(\aa)=\sum_j N_jv(D_j).
\]
The terms with $v(D_j)=0$ have no effect. By \eqref{eq:snc},
\[
 A_X(v)-t v(\aa)
 \geq\sum_j(A_j-tN_j)v(D_j)\geq0.
\]
For $N_j>0$ the coefficients are nonnegative by the choice of $t$;
for $N_j=0$ they equal $A_j>0$. The latter follows from
Lemma~\ref{lem:relativecanonical}, which gives $A_j\geq1$.
This proves the lower bound. A boundary divisor giving the minimum
proves the reverse inequality.

On a local base, a nonempty closed subset contains the closed point.
Each $\pi(D_j)$ is closed because $\pi$ is proper. There are finitely
many relevant components, their $A_j$ are positive integers, and
their $N_j$ are positive integers. The final assertion follows.
\end{proof}

\begin{lemma}[Common principalization]\label{lem:common}
A log principalization of a product of finitely many nonzero ideals
principalizes each factor, and the supports of the factors belong
to the same normal-crossings boundary.
\end{lemma}
\begin{proof}
Work in a local integral ring on the regular model. If
$I_1\cdots I_r=(g)$ with $g\ne0$, then
$I_1(g^{-1}I_2\cdots I_r)=\OO$. Write $1=\sum_\ell a_\ell b_\ell$
with $a_\ell\in I_1$ and $b_\ell\in g^{-1}I_2\cdots I_r$.
Each product belongs to the local ring, so one product $a_0b_0$
is a unit. For every $a\in I_1$,
$a/a_0=(ab_0)/(a_0b_0)$ belongs to that ring. Hence $I_1=(a_0)$.
The same argument applies to each $I_j$. Every prime factor of a
local equation for $I_j$ divides $g$. Since the local ring is
factorial and $g$ is a unit times a monomial in the boundary
parameters, each factor is a monomial in those parameters.
\end{proof}

\begin{proposition}[Formal continuity]\label{prop:formalcontinuity}
Assume that the nonzero ideals of $R$ admit log principalizations.
For every proper ideal $\aa\subseteq\mm$, with $\lct_R(0)=0$,
\begin{equation}\label{eq:formalcontinuity}
 \lim_{d\to\infty}\lct_R(\aa+\mm^d)=\lct_R(\aa).
\end{equation}
\end{proposition}
\begin{proof}
Suppose first that $\aa\ne0$. Principalize $\aa\mm$ and choose a
boundary divisor $E$ computing
$c=\lct_R(\aa)$ by Lemmas~\ref{lem:common} and~\ref{lem:evaluation}.
Write $N=\ord_E(\aa)>0$ and $A=A_R(E)$, so $c=A/N$.

If $\ord_E(\mm)>0$, then
$d\ord_E(\mm)\geq N$ for all sufficiently large $d$.
For those $d$, the divisor $E$ gives
$\lct_R(\aa+\mm^d)\leq c$. Inclusion gives the reverse inequality.

Now suppose $\ord_E(\mm)=0$. The image of $E$ is a nonempty closed
subset of the local base, so $E$ meets the closed fibre.
The support of the principalized maximal ideal is that fibre.
Consequently there is a component $F_0$ of the common boundary
meeting $E$ with
\[
 M_0=\ord_{F_0}(\mm)>0.
\]
Put $N_0=\ord_{F_0}(\aa)$ and $A_0=A_R(F_0)$.
Choose an irreducible component of $E\cap F_0$ and blow it up.
The centre is regular of codimension two because the boundary is
strict normal crossings. The exceptional divisor meets the strict
transform of $E$. Repeat, at each step blowing up their intersection
component over the chosen stratum. Denote the successive exceptional
divisors by $F_q$, $q\geq1$.

At a generic point of a centre, the two boundary equations are
regular parameters $u,v$. On the blowup, both have order one along
the new exceptional divisor, and the relative canonical coefficient
of this codimension-two blowup is one.
No third boundary component contains the generic point of the centre.
It follows by induction that
\begin{align}
 A_R(F_q)&=qA+A_0,\label{eq:blowupA}\\
 \ord_{F_q}(\aa)&=qN+N_0,\label{eq:blowupN}\\
 \ord_{F_q}(\mm)&=M_0.\label{eq:blowupM}
\end{align}
For example, the new canonical coefficient equals
$(A-1)+(A_R(F_{q-1})-1)+1$, so its log discrepancy is
$A+A_R(F_{q-1})$. The other recurrences are the corresponding
monomial-order calculations. All these divisors have closed-point
centre on $\Spec R$, by \eqref{eq:blowupM}.

For any $\varepsilon>0$, choose $q$ such that
\[
 \frac{qA+A_0}{qN+N_0}<c+\varepsilon.
\]
Then, for every $d$ with $dM_0\geq qN+N_0$,
\[
 c\leq\lct_R(\aa+\mm^d)
 \leq\frac{A_R(F_q)}{\ord_{F_q}(\aa+\mm^d)}
 =\frac{qA+A_0}{qN+N_0}<c+\varepsilon.
\]
This proves \eqref{eq:formalcontinuity}.
The construction is the normal-crossings approximation used in
\cite[Lemma~2.6]{dFM2009}, with the blowup calculation independent of
characteristic.

If $\aa=0$, the blowup of the closed point computes
$\lct_R(\mm^d)=n/d$; when $n=1$ the closed point is already a divisor.
The value tends to zero.
\end{proof}

\begin{lemma}[Completion for truncated ideals]\label{lem:completion}
Let $\bb\subseteq K[x_1,\ldots,x_n]$ satisfy
$(x_1,\ldots,x_n)^d\subseteq\bb\subseteq(x_1,\ldots,x_n)$.
Assume that $\bb$ admits a log principalization on $\A_K^n$.
Then
\begin{equation}\label{eq:completion}
 \lct_0(\A_K^n,\bb)=\lct_R(\bb R).
\end{equation}
\end{lemma}
\begin{proof}
Localize a principalization at the origin and base-change it by
\[
 A=K[x_1,\ldots,x_n]_{(x_1,\ldots,x_n)}\longrightarrow R.
\]
The map is faithfully flat with geometrically regular fibres because
$A$ is excellent. Its base change preserves regularity of the model
and of all boundary strata; hence it preserves strict normal
crossings. The base-changed model is integral: flatness makes each
irreducible component dominate the original integral model, hence
meet its common birational open; that open is now a nonempty open
of $\Spec R$, so it is integral. This is the regular-base-change argument of
\cite[Lemma~2.29]{BMP2023}.

By Lemma~\ref{lem:relativecanonical}, the relative canonical
Cartier divisor pulls back: the relative conormal determinant and
its generic trivialization commute with this flat base change.
The invertible ideal sheaf and its divisor pull back as well.

Every component of positive $\bb$-order lies over the origin,
since $\bb$ contains a power of its maximal ideal. On this fibre
the base change is the identity: both residue fields are $K$.
Thus the positive orders and the corresponding log discrepancies in
the two finite lists are the same. Formula~\eqref{eq:minimum}
proves \eqref{eq:completion}.
\end{proof}

\begin{corollary}\label{cor:formalerror}
Assume both clauses of $\LP_{n,p}$, or work in characteristic zero.
For every proper ideal $\aa\subseteq R$ and every $d\geq1$,
\[
 0\leq\lct_R(\aa+\mm^d)-\lct_R(\aa)\leq n/d.
\]
\end{corollary}
\begin{proof}
For $e\geq d$, let $\bb_e$ be the polynomial inverse image of
$\aa$ modulo $\mm^e$. Its sum with $(x_1,\ldots,x_n)^d$ is
$\bb_d$. Apply Proposition~\ref{prop:truncation} to these polynomial
ideals and Lemma~\ref{lem:completion} to their completions:
\[
 0\leq\lct_R(\aa+\mm^d)-\lct_R(\aa+\mm^e)\leq n/d.
\]
Let $e$ tend to infinity and use
Proposition~\ref{prop:formalcontinuity}.
\end{proof}

\begin{proposition}\label{prop:ffinite}
Let $K$ be algebraically closed of characteristic $p>0$.
The ring $R=K[[x_1,\ldots,x_n]]$ is excellent and $F$-finite
(its Frobenius endomorphism is finite),
and every residue field of $R$ is $F$-finite.
\end{proposition}
\begin{proof}
A complete Noetherian local ring is excellent
\cite[Tag~07QW]{Stacks}.
As $K$ is perfect, each series has a unique expression
\[
 f=\sum_{\alpha\in\{0,\ldots,p-1\}^n}x^\alpha f_\alpha^p.
\]
To obtain it, group the exponent vectors modulo $p$ and take the
unique $p$th roots of the coefficients. The displayed monomials
therefore form a basis for $R$ over $R^p$, of size $p^n$.
Frobenius is finite. Finiteness of Frobenius passes to quotients
and localizations: reduce a finite generating set modulo a prime,
then localize it. Since the residue field at a prime $P$ is
$\operatorname{Frac}(R/P)$, this proves the last assertion.
\end{proof}

\section{Constructibility at a fixed order}\label{sec:constructible}

Fix $n,d\geq1$. For a ring $B$, write $B[x]=B[x_1,\ldots,x_n]$,
and use $(x)$ for the ideal generated by the displayed
variables in that ring or its indicated quotient. Put
\[
 Q_{d,B}=B[x_1,\ldots,x_n]/(x_1,\ldots,x_n)^d,
 \qquad V_{d,B}=(x_1,\ldots,x_n)Q_{d,B}.
\]
Both are finite free $B$-modules in their monomial bases. For each
possible rank $r$, take the Grassmannian of rank-$r$ subbundles of
$V_{d,B}$. If $U$ denotes its universal subbundle, impose the closed
conditions that the maps
\[
 U\xrightarrow{x_j}Q_{d,B}\longrightarrow Q_{d,B}/U
 \quad (1\leq j\leq n)
\]
vanish. The finite disjoint union of these closed subschemes is
denoted by $S_{d,B}$. For every $B$-algebra $L$ that is a field, its
$L$-points parametrize exactly the ideals of $Q_{d,L}$ contained in
$V_{d,L}$. Equivalently, they parametrize polynomial ideals $\bb$ with
$(x)^d\subseteq\bb\subseteq(x)$.

Let $\mathcal J_d$ be the inverse image of $U$ in
$\OO_{S_{d,B}}[x_1,\ldots,x_n]$. The quotient by $\mathcal J_d$ is
the universal Grassmannian quotient $Q_{d,B}/U$, a locally free
module over the parameter space. Its flatness shows that the exact
sequence defining $\mathcal J_d$ remains exact on every fiber.
Thus its fibers are precisely the ideals just described.

\begin{proposition}\label{prop:constructible}
Assume clause~\textup{(i)} of $\LP_{n,p}$ and put
$S_d=S_{d,\Fp}$. There is a finite partition of $S_d$ into
constructible subsets $C_1,\ldots,C_s$, with labels
$\gamma_1,\ldots,\gamma_s\in\Q_{>0}$, such that for every
algebraically closed field $L$ of characteristic $p$ and every
$z\in C_j(L)$,
\[
 \lct_0(\A^n_L,\mathcal J_{d,z})=\gamma_j.
\]
The same assertion holds over $\Q$ in characteristic zero.
\end{proposition}
\begin{proof}
It is enough to find a dense open subset with constant geometric
threshold on each reduced irreducible locally closed parameter
space. Noetherian induction will then give the finite partition.
Let $S$ be such a space, with function field $F$. Resolve the
universal ideal on $\A^n_{\overline F}$, where $\overline F$ is an
algebraic closure of $F$. The hypothesis applies to this
$n$-dimensional smooth variety. Since the ideal contains $(x)^d$,
the resolution is an isomorphism outside the origin.

The resolution, its finitely many boundary divisors, and its ideal
and canonical-divisor identities are specified by finitely many
equations and morphisms. They therefore descend to a finite field
extension $F'/F$. This extension is allowed to be inseparable.
After enlarging it, the source and the boundary components descend
as geometrically integral smooth schemes, and all boundary
intersections have the required smoothness and codimension.
Take the normalization $T$ of a dense affine open of $S$ in $F'$.
It is finite over that open, because schemes of finite type over
a field are excellent.

Spread the finite data to $T$ and replace $T$ by a dense open
$T^0$. We obtain a proper morphism
\[
 f:Y\longrightarrow\A^n_{T^0}
\]
such that $Y\to T^0$ is smooth with geometrically integral
$n$-dimensional fibers, and $f$ is an isomorphism off the origin
section. There are relative effective Cartier divisors $E_j$ whose
geometric fibers have strict normal crossings, and integers
$N_j\geq0$ and $k_j$, independent of the point of $T^0$, for which
\begin{equation}\label{eq:familydata}
 \mathcal J_d\OO_Y=\OO_Y\Bigl(-\sum_jN_jE_j\Bigr),
 \qquad K_{Y/\A^n_{T^0}}=\sum_jk_jE_j.
\end{equation}
Here the second identity is defined by the determinant of the map
between relative cotangent bundles, namely the map of line bundles
\[
 f^*\Omega^n_{\A^n_{T^0}/T^0}
 \longrightarrow\Omega^n_{Y/T^0}.
\]
It makes sense even if $T^0$ is singular.

We spell out the shrinking in this construction. Properness and the
given isomorphism on the complement descend with the finite
presentation data. Smoothness is open. For the boundary, retain the
finite list of all intersections, and remove the images of their
nonsmooth loci and of components with an incorrect relative
dimension. The ideal identity and the determinant identity in
\eqref{eq:familydata} are equalities of coherent sheaves and their
sections. Their kernels, cokernels, and additional supports have
empty generic fiber; their constructible images miss a dense open
of $T$. Removing these images preserves the identities on every
fiber. Geometric integrality of the source and the chosen divisor
fibers also holds after shrinking. These are the usual
finite-presentation and geometric-fiber spreading statements
\cite[Tags~01ZM, 0559, 081F]{Stacks}.

Every $E_j$ with $N_j>0$ lies over the origin section. It is proper
over $T^0$, and its image is closed and contains the generic point.
Thus it has nonempty fiber at every point of $T^0$.
Every exceptional prime of a geometric fiber lies over the origin,
since $f$ is an isomorphism elsewhere. Its order on
$\mathcal J_d\subseteq(x)$ is positive, so it belongs to the
displayed normal-crossings support. Every geometric fiber of $f$
is consequently a log principalization. The finite discrepancy
formula, Lemma~\ref{lem:evaluation}, gives its threshold as
\begin{equation}\label{eq:familylabel}
 \gamma=\min_{N_j>0}\frac{k_j+1}{N_j}.
\end{equation}
If a designated divisor splits on a geometric fiber, its components
retain the same two coefficients, so the minimum is unchanged.

Now use the finite morphism $T\to S$. The image of $T\setminus T^0$
is a proper closed subset of $S$. Remove it. Every geometric point
of the resulting nonempty open $S^0$ lifts to $T^0$, including when
$F'/F$ is inseparable. Algebraically closed extension of the ground
field preserves the threshold by Lemma~\ref{lem:etale}. Therefore
the threshold is $\gamma$ throughout $S^0$.

Apply the construction to the irreducible components of the reduced
complement. There are finitely many such components, and their
dimensions are smaller. Induction on dimension terminates and gives
a finite constructible cover; a finite disjoint refinement gives
a partition. Everything starts over $\Fp$
(or over $\Q$), so the resulting subsets are constructible over
that same field. The rational numbers in \eqref{eq:familylabel} are
labels of the subsets; they are not interpreted as field elements
in characteristic $p$.
\end{proof}

\section{Generic limits in a fixed characteristic}\label{sec:generic}

We give the finite-order transfer and the construction of the
complete-local ideal explicitly. Let $\UU$ be a nonprincipal
ultrafilter on the positive integers. A statement holds for
$\UU$-almost every $i$ if the set of indices where it holds belongs
to $\UU$. Every cofinite set belongs to $\UU$; for a finite
partition of the indices, exactly one part belongs to $\UU$.

For algebraically closed fields $k_i$ of characteristic $p$, define
$K=\prod_{\UU}k_i$: two sequences represent the same element if
they agree for $\UU$-almost every index. Addition and multiplication
are componentwise. A nonzero element is invertible by taking
componentwise inverses on the set where it is nonzero. Thus $K$ is
a field of characteristic $p$. It is algebraically closed: for a
nonconstant polynomial of fixed degree over $K$, represent its
coefficients by sequences, retain the set where its leading
coefficient is nonzero, and choose a root in each corresponding
$k_i$. The sequence of roots gives a root in $K$.

Polynomial equations and inequations in finitely many represented
elements hold over $K$ exactly when they hold for $\UU$-almost
every $i$. The same is true for finite Boolean combinations of
these conditions. Matrix ranks can be expressed by the vanishing
and nonvanishing of finitely many minors, so finite-dimensional
linear-algebra conditions transfer as well. These elementary
facts suffice for the construction below.

\begin{lemma}\label{lem:inverseideal}
For every $i$, suppose $I_{i,d}$ is an ideal in $Q_{d,k_i}$
contained in $V_{d,k_i}$, and the transition map sends
$I_{i,d+1}$ onto $I_{i,d}$ for every $d$. Then there are ideals
$I_d\subseteq Q_{d,K}$ with the same transition property and an
ideal $\aa\subseteq\mm= (x_1,\ldots,x_n)K[[x_1,\ldots,x_n]]$
whose image modulo $\mm^d$ is exactly $I_d$.
\end{lemma}
\begin{proof}
Fix $d$. The dimensions of $I_{i,d}$ have finitely many possible
values, and its Grassmannian has a finite standard affine cover.
Choose the dimension and chart that occur on a set in $\UU$.
The chart expresses $I_{i,d}$ by a matrix with a fixed identity
minor. Take the ultraproduct of the remaining entries. Its row
space defines a subspace $I_d\subseteq Q_{d,K}$ of the selected
dimension. The conditions of containment in $V_{d,K}$ and invariance
under multiplication by the $x_j$ are finite matrix conditions;
they pass to $K$. Thus $I_d$ is an ideal. For any fixed $d$, the
surjectivity $I_{i,d+1}\to I_{i,d}$ also passes to the limit by the
rank criterion. These statements are applied separately for each
$d$.

Set $R=K[[x_1,\ldots,x_n]]$ and define
\begin{equation}\label{eq:inverseideal}
 \aa=\{f\in R:f\bmod\mm^d\in I_d\text{ for every }d\}.
\end{equation}
This is an ideal. To see that its image at level $d$ is all of
$I_d$, start with an arbitrary $u_d\in I_d$. Successively choose
$u_{e+1}\in I_{e+1}$ mapping to $u_e$ for $e\geq d$ and use the
given transitions for $e<d$. The resulting compatible coefficients
define a power series $f\in R$. It belongs to $\aa$ and maps to
$u_d$. Since $R$ is Noetherian, $\aa$ is finitely generated. Finally
$I_1=0$, so $\aa\subseteq\mm$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
The case $c=0$ is immediate. Suppose $c>0$; after deleting finitely
many indices, write
\[
 c_i=\lct_{x_i}(X_i,\aa_i),\qquad
 0\ne(\aa_i)_{x_i}\subseteq\mm_{x_i},
\]
where $X_i$ is smooth of dimension $n$ over an algebraically
closed field $k_i$ of characteristic $p$.
For each $i$, fix one system of \'etale coordinates at $x_i$.
Lemma~\ref{lem:polytrunc} gives compatible polynomial ideals
$\bb_{i,d}$, containing $(x)^d$, whose thresholds satisfy
\begin{equation}\label{eq:sequencebound}
 c_i\leq\lct_0(\bb_{i,d})\leq c_i+n/d.
\end{equation}
Apply Lemma~\ref{lem:inverseideal} to
$I_{i,d}=\bb_{i,d}/(x)^d$. Put $R=K[[x_1,\ldots,x_n]]$ and
$\mm=(x)R$. Write $\bb_d\subseteq K[x]$ for the
inverse image of $I_d$. By construction,
\begin{equation}\label{eq:bbformal}
 \bb_d R=\aa+\mm^d.
\end{equation}

For a fixed $d$, the points of $S_d$ corresponding to $I_{i,d}$
select one of the finitely many strata in
Proposition~\ref{prop:constructible} for $\UU$-almost every $i$.
On the selected Grassmannian chart, membership in that stratum
is a finite Boolean combination of polynomial equations and
inequations with coefficients in $\Fp$. It therefore holds for
the point corresponding to $I_d$. If $\lambda_d$ is the rational
label of this stratum, then
\begin{equation}\label{eq:labeltransfer}
 \lct_0(\bb_{i,d})=\lambda_d
 \quad\text{for $\UU$-almost every $i$},\qquad
 \lct_0(\bb_d)=\lambda_d.
\end{equation}
The transfer is applied separately at each fixed order $d$.

For every $\varepsilon>0$, all sufficiently large $i$ satisfy
$|c_i-c|<\varepsilon$. Intersect this cofinite set with the set in
\eqref{eq:labeltransfer} and use \eqref{eq:sequencebound}. It gives
$c-\varepsilon\leq\lambda_d\leq c+\varepsilon+n/d$.
Letting $\varepsilon$ decrease to zero yields
\begin{equation}\label{eq:squeeze}
 c\leq\lambda_d\leq c+n/d.
\end{equation}
By Lemma~\ref{lem:completion} and \eqref{eq:bbformal},
$\lambda_d=\lct_R(\aa+\mm^d)$. Proposition~\ref{prop:formalcontinuity}
now gives
\[
 c=\lim_{d\to\infty}\lambda_d=\lct_R(\aa).
\]
If $\aa=0$, the middle term is the limit of $n/d$, contradicting
$c>0$. Thus $\aa\ne0$, and its threshold is rational by
Lemma~\ref{lem:evaluation}.
\end{proof}

\section{Characteristics tending to infinity}\label{sec:arithmetic}

The next lemma supplies resolutions only for a fixed truncation
order. Its arithmetic content is also present in the nonstandard
scheme constructions of \cite[\S3 and the proof of Theorem~4.1]{BHMM2012}.

\begin{lemma}\label{lem:arithmetic}
For each fixed $n,d$, there is an integer $N_d\geq1$ and a finite
constructible partition of $S_{d,\Z[1/N_d]}$, with positive
rational labels, which computes the ordinary threshold of the
universal ideal at every geometric point.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:constructible} over $\Q$. Keep the
resolution data used in its proof on every stratum: the finite
surjective cover, the proper morphism to affine space, the smooth
source, the boundary divisors and all their intersections, and
the two identities in \eqref{eq:familydata}. In characteristic
zero the resolutions can be chosen projective. The resulting
finite list of schemes, morphisms, coherent sheaves, and sections
descends to $\Z[1/N]$ for some positive integer $N$.

We may enlarge $N$ so that all of these data have the same required
properties in every remaining characteristic. Here are the
conditions that must be retained. The strata must be disjoint
and cover $S_d$; the finite covers must be surjective; the
sources must be smooth with geometrically integral
$n$-dimensional fibers; the boundary intersections must be smooth
of their specified relative codimensions or empty. The morphisms
must remain projective and be isomorphisms outside the origin;
the ideal and determinant-divisor identities must hold; and each
positive-order divisor must have nonempty fibers over its cover.

The scheme and morphism data, their compositions, and the prescribed
isomorphisms descend by finite presentation. Projectivity is
retained by descending a chosen projective embedding. For the
remaining conditions, the bad loci are constructible. For the
ideal and determinant identities, one may use the supports of
the relevant kernels and cokernels. Smoothness and relative
dimension are checked on the finite list of strata and
intersections. Geometric integrality is constructible for these
finite-presentation families \cite[Tags~055B, 0579]{Stacks},
and properness controls nonempty
fibers of the boundary divisors. Coverage, disjointness, and
surjectivity are likewise conditions on constructible images.
Each bad locus has empty fiber over $\Q$. Its image in
$\Spec\Z[1/N]$ is constructible and misses the generic point.
A constructible subset of this one-dimensional integral scheme
which misses the generic point is finite: write it as a finite
union of locally closed sets, each contained in a proper closed
subset. Thus finitely many more primes remove all bad loci.
Let $N_d$ be the resulting integer.

Every geometric point in a stratum now lifts to its finite
surjective cover. There its fiber has a log principalization with
the same ideal orders and discrepancies as in characteristic zero.
The finite formula \eqref{eq:familylabel} computes its threshold.
The integers $N_d$ may vary with $d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:varying}]
Again it suffices to treat $c>0$. Choose ideals and fixed \'etale
coordinates as in the proof of Theorem~\ref{thm:fixed}. The
polynomial ideals $\bb_{i,d}$ satisfy \eqref{eq:sequencebound} by
the characteristic-independent results of Section~\ref{sec:jets}.
Let $K=\prod_{\UU}k_i$. The same componentwise argument shows that
$K$ is algebraically closed. Its characteristic is zero: every
positive integer is nonzero in $k_i$ for all sufficiently large
$i$, since $p_i\to\infty$.

Apply Lemma~\ref{lem:inverseideal} to
$I_{i,d}=\bb_{i,d}/(x)^d$. Let $I_d$ be the resulting ideals over
$K$, let $\bb_d\subseteq K[x]$ be their polynomial inverse images,
and put $R=K[[x_1,\ldots,x_n]]$ and $\mm=(x)R$. The lemma produces
one ideal $\aa\subseteq R$ with $\bb_dR=\aa+\mm^d$ for every $d$.

Fix $d$. Only finitely many indices have $p_i$ dividing $N_d$.
The finite partition in Lemma~\ref{lem:arithmetic} therefore
selects a rational label $\lambda_d$ for $\UU$-almost every $i$.
The polynomial equations defining its strata have coefficients
in $\Z[1/N_d]$, which are defined on this set of indices. The
finite-equation transfer used in \eqref{eq:labeltransfer} applies
and gives
\[
 \lct_0(\bb_{i,d})=\lambda_d
 \quad\text{for $\UU$-almost every $i$},\qquad
 \lct_0(\bb_d)=\lambda_d
\]
for the corresponding polynomial ideal over $K$. The real
convergence and \eqref{eq:sequencebound} again imply
\eqref{eq:squeeze}.

In characteristic zero, log principalization
on the varieties and complete regular local rings used here is
available; see \cite[\S2]{dFM2009}. Lemma~\ref{lem:completion} and
Proposition~\ref{prop:formalcontinuity} give
\[
 c=\lim_d\lambda_d=\lct_R(\aa)\in\Q.
\]
The case $\aa=0$ would give $c=0$, so $\aa\ne0$ when $c>0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:allp}]
Choose a prime $p_i$ realizing each term of the sequence. If one
prime occurs infinitely often, the corresponding subsequence
has the same limit, which is rational by Theorem~\ref{thm:fixed}.
Otherwise each bounded set of primes occurs only finitely often.
Consequently $p_i\to\infty$, and Theorem~\ref{thm:varying} applies.
\end{proof}

\section{Fixed rational exponents}\label{sec:exponents}

The same conclusions hold for products with a fixed finite list
of positive rational exponents. Let $\aa_1,\ldots,\aa_r$ be
nonzero coherent ideals whose product is proper at $x$, and fix
$e_1,\ldots,e_r\in\Q_{>0}$. Set
\[
 \lct_x\Bigl(X,\prod_{j=1}^r\aa_j^{e_j}\Bigr)
 =\inf_{\substack{E\\x\in c_X(E),\ \sum_j e_j\ord_E(\aa_j)>0}}
 \frac{A_X(E)}{\sum_j e_j\ord_E(\aa_j)}.
\]
Choose a positive integer $D$ with $m_j=De_j\in\Z_{>0}$ for
every $j$, and put $\bb=\prod_j\aa_j^{m_j}$. For each relevant
divisor,
\[
 \ord_E(\bb)=\sum_jm_j\ord_E(\aa_j)
 =D\sum_je_j\ord_E(\aa_j).
\]
Taking infima gives
\[
 \lct_x\Bigl(X,\prod_j\aa_j^{e_j}\Bigr)=D\lct_x(X,\bb).
\]
The same $D$ works for every term of a sequence. Dividing a
convergent sequence by $D$, applying the appropriate theorem,
and multiplying its rational limit by $D$ proves the assertion.

\bigskip
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}

\smallskip
\noindent\emph{Email address:}
\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}

\end{document}